\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor}
\usepackage[unicode]{hyperref}
\definecolor{teal}{HTML}{006358}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={An exact scalar law for mixed products in the Ganz tensor construction},
  pdfauthor={yong Li},pdfkeywords={tensor rank, integral tensors, lattices, grouped products}}
\title{\LARGE\bfseries An exact scalar law for mixed products\\[2pt]in the Ganz tensor construction}
\author{yong Li}
\date{}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb Z_{>0}}
\newcommand{\R}{\mathrm R_{\Z}}
\newcommand{\X}{\mathcal X}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\Hy}{\mathcal H}
\newcommand{\bo}{\boxtimes}
\newcommand{\tr}{\mathsf T}
\newcommand{\J}[1]{\href{https://hexagonmath.org/pdf/2612.03148v1\#page=#1}{[J, p.~#1]}}
\newcommand{\secx}[1]{\section{#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\lcm}{\operatorname{lcm}}

\begin{document}
\maketitle
\begin{abstract}
For a tensor with independent third slices, consider the positive integer
multipliers for which the integral rank of the scaled tensor attains the third
flattening bound. We determine this set for arbitrary finite grouped products
of the encoded tensors in Ganz's rank and subrank construction. The
programming sets need not agree, the designated primes may repeat, and the
multiplier may have arbitrary prime support. The criterion uses only the
one-copy sets on divisors of the proposed multiplier. Its proof constructs a
rational basis of integral rank-one matrices in which each dual coordinate has
denominator one or a single designated prime to the first power. This permits
different allocations of the multiplier for different primes. We show that the
number of mutually incompatible allocations can be arbitrarily large. We also
give an associative composition law that recovers the spectrum of a product
from the spectra of already grouped blocks.
\end{abstract}

\secx{Introduction}\label{sec:intro}
Let $H$ be a three-way integer tensor with $c$ third slices linearly independent
over $\Q$. The rational flattening bound $\R(dH)\ge c$ holds for every
nonzero integer $d$. Equality need not be invariant under scaling: a rational
rank decomposition may use denominators which are cleared by some multipliers
but not by others. We study the \emph{scalar spectrum}
\[
                   \D(H)=\{d\in\N:\R(dH)=c\}.
\]
Here $\R$ is the minimum number of outer products of three integer vectors
whose sum is the tensor. Our spectrum is a divisibility up-set, not a space
of monotone homomorphisms as in the asymptotic spectrum of tensors
\cite{Strassen}.

We use the encoded inputs of the original pencil of Ganz \cite{J},
version 1, including its isolated entry. Each input comes with a finite
\emph{programming set} of primes and a \emph{designated prime} outside that set.
On a support contained in every programming set, Ganz's Theorem~15.1
\J{60} describes the feasible exponent vectors by a Minkowski sum.
The question in \cite[Section~18.4, second paragraph]{J} is what happens
without the common-support assumption. At a designated prime a congruence
shared by all normalized points can no longer be used for descent once the
multiplier is divisible by that prime. The answer must keep track of which
coordinates actually require it.

The distinction is already visible in lattice language. Clearing all
coefficients of a rational basis at once records only the least common
multiple of its row denominators. In a product, however, a different
basis of the other factor can be used for each row. We will show that
for the present family this freedom accounts for the entire gap between
a single allocation of denominators and the exact scalar law.

\subsection{Main result}
For $k\ge1$ let $L=T_1\bo\cdots\bo T_k$ and $\D_i=\D(T_i)$.
The product groups the row indices together, the column indices together,
and the slice indices together. Thus its slices are the Kronecker products
of the individual slices. It has $r^k$ independent slices, where $r$ is the
common number in one slot. Neither the tensors nor their designated primes
need be distinct.

Write $\mathcal P(d)$ for the prime divisors of $d$.
The product of up-sets is the set of multiples of products of one member
from each set; the empty product is $\N$. For a set of primes $P$ define
\[
     G(P)=\{i:\D_i\cap P=\varnothing\},\qquad C(P)=\prod_{i\in G(P)}\D_i .
\]
\begin{theorem}[One-copy formulation]\label{th:oracle}
For every positive integer $d$,
\[
\boxed{\quad d\in\D(L)\quad\Longleftrightarrow\quad
  \exists P\subseteq\mathcal P(d)\quad
  \forall u\in P\cup\{1\}:\quad d/u\in\prod_{i\in G(P)}\D_i .\quad}
\]
The allocations on the right may depend on $u$.
\end{theorem}

After removing the slots covered by $P$, one tests $d$ and each $d/p$
separately. Requiring a single allocation after division by
$\prod_{p\in P}p$ would be stronger. For instance, if the remaining minimal costs are
$9$ and $49$, then $441/3$ is divisible by $49$ and $441/7$ by $9$,
but $441/21$ is divisible by neither. This illustrates the arithmetic only;
Proposition~\ref{prop:incomp} constructs examples in the encoded family
requiring arbitrarily many incompatible allocations.

Theorem~\ref{th:oracle} asks for no mixed-product rank oracle. It is a finite
reduction to the tables $\D_i$ on divisors of $d$, not a general algorithm
for computing those tables. Negative multipliers have the same answer as
their absolute values, and zero never attains the positive bound.

\subsection{Method and related work}
For an independent list of integral outer products spanning a slice space
over $\Q$, the least common denominator of the dual coordinates is the
exponent of a lattice quotient. Its value alone does not say which inverse
rows need a given prime. Theorem~\ref{th:sep} constructs a basis for which
each row has denominator one or a single designated prime, to the first
power. This allows us to tensor different basis columns with different
inner bases. The resulting list still has exactly the flattening length.

Two antecedents distinguish the construction from a general denominator
clearing argument. For a different pencil, Ganz
\cite[Sections~8.2--8.3]{G0} assigns distinct auxiliary primes to columns
of a triangular family and uses one extra outer product to generate the
lattice. For the present pencil, \cite[Section~8]{J} controls the prime
support of a completion determinant. Here the primes are prescribed, can
repeat, and must be separated without adding a column. Our induction
retains three coordinates in each selected slot. One of them reserves a
column for the next congruence; the congruences themselves hold on the
full matrices, even when the coordinate projection loses information.

Other local and asymptotic results address different questions.
Sheshadri \cite[Theorems~4.1 and~4.11]{Sheshadri} studies localization
of asymptotic rank and removal of sublinear denominator exponents under
a residue-ring bound. Alasmari \cite{Alasmari} studies integral restrictions
of weighted diagonal tensors, and Liu and Liu \cite{Liu} study catalytic
conversions with bounded map denominators. The problem here concerns the
exact flattening length of each finite product, without auxiliary
conversion maps or a limiting operation.

\lead{Structure and dependencies.}
Sections~\ref{sec:pencil}--\ref{sec:assembly} prove the main result.
Section~\ref{sec:arith} verifies the required arithmetic properties from the
equations of \cite{J}. These arguments assume given encoded inputs, not a
new proof of the existence of the encoding. Section~\ref{sec:generators}
gives a formula in terms of individual integer circuits.
Sections~\ref{sec:incomp}--\ref{sec:decision} treat strictness, rowwise
constraints and decision problems. The examples using prescribed programs
also invoke the effective encoding and record-cost theorem of \cite{J}.
Section~\ref{sec:combine} determines the spectrum even if only the spectra
of grouped blocks are available.

\secx{Normalized points and the slice lattice}\label{sec:pencil}
Undo the two fixed unimodular changes of \J{32}. Write $W_i$ for the integral
slice module, $r$ for its rank, $\alpha_i(M)=M_{a0}$ for the first pivot,
and $q_i$ for its designated prime. Write $W_I=\bigotimes_{i\in I}W_i$,
with $W_\varnothing=\Z$. A simple matrix is a nonzero outer product;
for $W_I$ this refers to the grouped row and column modes, not to a product across slots.
Define
\[
\begin{split}
 \X_i&=\{X\in W_i\otimes\Q:\rk X=1,\ \alpha_i(X)=1\},\\
 \delta(X)&=\min\{b\in\N:bX\text{ has integral entries}\},\\
 \B_i&=\{b\in\N:\exists X\in\X_i,\ \delta(X)\mid b\},\qquad
 \B_G=\prod_{i\in G}\B_i .
\end{split}
\]
We use \emph{all} rational points, including the extra choices.
Write $[k]=\{1,\ldots,k\}$. When the index is clear, $\B$ and $\X$
refer to the current slot.

\begin{theorem}[Normalized-point formulation]\label{th:cost}
An integer $d>0$ belongs to $\D(L)$ if and only if for some subset $E\subseteq[k]$,
with $G=[k]\setminus E$ and $P_E=\{q_i:i\in E\}$, one has
\begin{equation}
       \prod_{p\in P_E}p\mid d,\qquad
       d\in\B_G,\qquad d/p\in\B_G\quad(p\in P_E).                   \label{cost}
\end{equation}
The product is over distinct primes.
\end{theorem}

\subsection{The part of the pencil used in the proof}
We recall the coordinate rules to specify exactly which properties of
\cite{J} are needed. In one slot suppress $i$ and write $p=q_i$, $e=e_i$.
An integral slice list is called \emph{split} if its map from the free
module of coefficient vectors into the ambient matrix lattice has an
integral left inverse. In particular its image is saturated, and inclusion
of the image remains injective modulo every prime.

\lead{The lattice.}
Use the indices of \cite[Sections~6.1--6.3]{J}. The ordinary indices consist
of the circuit wires and a unit index $u$, on each side. They include the
input $\iota$ and the system selector $j$. The ordinary linear forms $F_h$
include the ties $M_{vu}-M_{uv}$ for each wire $v$; the other forms are
the circuit equations with products, linear terms and constants read in
cells $(v,w),(v,u),(u,u)$ respectively. Every form has a private pair of
slack indices $h^+,h^-$. With two further rows $a,b$ and a column $0$,
write $\alpha=M_{a0}$ and $\beta=M_{b0}$. The core is given by
\begin{gather*}
 M_{u0}=\alpha+\beta,\qquad M_{\iota0}=e(\alpha+\beta),\\
 M_{au}=\alpha,\quad M_{bu}=\beta,\quad M_{aj}=0,\quad M_{bj}=\beta,\\
 M_{s0}=M_{as}=M_{bs}=0 \quad(s\text{ slack}),\qquad
 M_{h^+,h^+}-M_{h^-,h^-}=F_h(M).
\end{gather*}
There is one private column supported at each core row other than $b$,
one private row supported at each core column other than $0$, and one
isolated unit. All unspecified positions outside the core are zero.

Let $E_{ij}$ denote matrix units, and use $e_v$ for coordinate vectors.
Two pivot columns are
\[
 D_a=e_a(e_0+e_u)^\tr+(e_u+e e_\iota)e_0^\tr,\qquad
 D_b=e_b(e_0+e_u+e_j)^\tr+(e_u+e e_\iota)e_0^\tr.
\]
The other basis elements are integral outer products. They include the
private, isolated and free border units and all off-diagonal units involving
a slack index in the block away from rows $a,b$ and column $0$. Use the
outer square of $e_{h^+}+e_{h^-}$ for each slack pair. For every ordinary
cell $(v,w)$ use $(e_v+z)(e_w+z)^\tr$, where $z$ sums the slack vectors
corresponding to the signed occurrences of that cell (positive occurrences
use $h^+$ and negative ones $h^-$). In particular a cell absent from the
forms gives an actual unit. Read the pivots, eliminate the ordinary block,
then the equal residual diagonals of each slack pair and finally the free
units. This gives integral coordinates uniquely by linear operations on
entries. Hence $W$ is split, and tensoring the left inverses proves splitness
for every $W_I$ after regrouping.

\lead{Normalized outer products.}
For $X=xy^\tr\in\X$ we can take $x_a=y_0=1$. The boundary gives
$y_u=1$, $y_j=0$, $x_b=0$, $x_u=1$, $x_\iota=e$. All slack coordinates
vanish. The nonzero column-zero coordinate kills private and isolated
rows; two nonzero core entries of $x$ kill private columns, and the
isolated column also vanishes. The ties identify the two ordinary vectors
and the other forms impose the first system. Conversely these rules complete
every first-system solution to a normalized point \cite[Section~7]{J}.

At each prime the minimum valuation on the left vector equals that on
the right vector: the nonintegral entries, if any, occur among the common
ordinary wires, and each vector contains a unit. The minimum valuation of
an outer product is the sum of the two minima. Thus $\delta(X)$ is the
square of the least common vector denominator. If
$c(b)=\prod_\ell\ell^{\lfloor v_\ell(b)/2\rfloor}$, then
\[
 b\in\B_i \quad\Longleftrightarrow\quad
 \exists\,x,y\in\Z^n:\quad x_a=y_0=c(b),\quad xy^\tr\in W_i .
\]
Indeed one scales both normalized vectors by $c(b)$, or divides both
integral vectors by it. By the arithmetic verification in
Section~\ref{sec:arith}, all normalized points are integral at $p$ and
have the same reduction there. In particular $p\nmid\delta(X)$.

\lead{A simple basis for the pivot kernel.}
Set $m_1=e-1$, $m_2=(e-1)^2+4$ and let $\kappa$ be the terminal
degree bound of \J{28}. The two extra choices of the second system have
tag values $Z_{\rm tag}=1/m_v$ and $H_w=\mathbf1_{\{w=v\}}$ for choice
$v=1,2$. Each vector becomes integral on multiplication by $m_v^\kappa$.
The copies of $Z_{\rm tag}^\kappa,Z_{\rm tag}^\kappa H_1,
Z_{\rm tag}^\kappa H_2$ are terminal: the two cells coupling the first
copy to the others give free units. Replace $D_b$ and these two units
by the cleared products and a linear combination of the units.
On the three vacated coordinates the matrix is
\[
 \begin{pmatrix}
 m_1^{2\kappa}&m_2^{2\kappa}&0\\
 1&0&h\\0&1&h'
 \end{pmatrix}.
\]
Its determinant is $-m_1^{2\kappa}h-m_2^{2\kappa}h'$, which can be
made one since the two odd $m_v$ are coprime. The combination remains
simple because the units share a row. Thus $W$ has an integral basis
consisting of $D_a$ and a simple basis of $\ker\alpha$, with all other
kernel generators unchanged \cite[Section~8]{J}.

\lead{Grouped rigidity.}
Let $fg^\tr\in(W\otimes V)\otimes\Q$, with $V$ another split matrix
lattice. Write $f_i,g_j$ for auxiliary blocks. If $H=f_ag_0^\tr\ne0$,
choose auxiliary coordinates $s,t$ with $f_a(s)g_0(t)\ne0$. Evaluation
and normalization there give a point $xy^\tr\in\X$. For $hy^\tr\in
W\otimes\Q$ the selector kills the opposite pivot; column zero fixes
the unit coordinate, kills the slack, private and isolated rows, and
the ties then give $h=h_ax$. For $xk^\tr\in W\otimes\Q$, row $a$
fixes $k_u=k_0$ and kills the slack entries, support kills private and
isolated columns, and the ties give $k=k_0y$. Both conclusions include
the zero multiple. Varying $s$ and $t$ separately proves
\[
                fg^\tr=(xy^\tr)\otimes H .
\]
If the grouped matrix is integral, $H$ belongs to $V$ by pivot projection
and splitness. This is the descent mechanism of \cite[Sections~7.1 and~15]{J}.
It makes no factorization assumption on a grouped simple matrix with
zero pivot block.

\secx{Descent and the separated basis theorem}\label{sec:descent}
For a rational basis of integral matrices $(K_j)$ in $W_E$ write $\lambda_j$
for the dual rows and $h_j$ for their least positive denominators on $W_E$:
$h_j=\min\{h\in\N:h\lambda_j(W_E)\subseteq\Z\}$.
These are the row denominators of the inverse coordinate matrix.

More generally, let $W$ have split third slices, and let $B$ list a
rational basis of integral matrices in lattice coordinates. The condition
$dW\subseteq B\Z^{\rk W}$ is equivalent to $dB^{-1}$ being integral.
If the columns are simple, this is exactly the condition for these
columns to yield a decomposition at the flattening bound: the coefficients
of the scaled slices give the third vectors. Conversely, any decomposition
at this bound has the right number of columns, and the rational flattening
forces their span to be the rational slice space. Splitness then puts
the integral columns in the lattice. An integral matrix of rational rank one
is an integral outer product, since every column is an integral multiple
of the primitive vector on the common column line.

For comparison with lattice terminology, let $m(S)$ be the index of
the lattice generated by a sublist $S$ in its saturation
\cite[Section~2]{DM}. Then
\[
                      h_j=\frac{|\det B|}{m(B\setminus j)} .
\]
Indeed the entries of row $j$ of the adjugate are the signed maximal minors
of the list with column $j$ deleted. Their gcd is the index just defined
by Smith normal form and divides $\det B$ by expansion along column $j$.
Even the whole column lattice does not specify the denominators attached to
a particular list: the columns $e_1,e_1+3e_2,e_3,e_3+7e_4$ give
$(3,3,7,7)$. Replacing column three by $e_3-e_1$ preserves the lattice
but gives $(21,3,7,7)$, as the first inverse row becomes the sum of the
old first and third rows.

\begin{proof}[Necessity in Theorem \ref{th:cost}]
A decomposition of $dL$ of length $r^k$ provides integral simple matrices
whose integral span contains $dW_{[k]}$. The rational flattening bound implies they are
a rational basis; splitness puts them in $W_{[k]}$.
Since $dW_{[k]}$ is contained in the integral span, every initial
$h_j$ divides $d$. Start with $E=[k]$, $G=\varnothing$ and this basis. Maintain the invariant
\[
 K_j\in W_E\text{ integral simple},\qquad h_j\mid d,\qquad
                           d/h_j\in\B_G\quad\text{for every }j .
\]
Suppose $i\in E$ and $p=q_i$ divides no $h_j$. The basis is then invertible
over $\Z_{(p)}$. Put $V=W_{E\setminus\{i\}}$, $c=\rk V$. By the pivot factorization
all columns with nonzero pivot block have the form $X_{ij}\otimes H_j$.
Their reductions lie in a fixed line tensored with $\overline V$.
Independence limits their number to $c$, while surjectivity of pivot projection
requires at least $c$. Thus the $H_j$ form a rational basis of $V$.

Keep those indices only. Write $H_j=u_j K'_j$ with $u_j$ the positive content
and $K'_j$ primitive. The latter is in $V$ by splitness and is an integral outer
product: every column of an integral rank-one matrix is an integral multiple of
a primitive vector on its column line. A linear combination over $\Z$ of the entries of $K'_j$
is one. Applying this combination to the corresponding blocks of the
integral matrix $X_{ij}\otimes u_j K'_j$ shows that $u_j X_{ij}$ is
integral, i.e. $\delta(X_{ij})\mid u_j$.
Project the old expansion of $D_{a,i}\otimes M$, $M\in V$, to the pivot:
\[
                  \lambda'_j(M)=u_j\,\lambda_j(D_{a,i}\otimes M).
\]
Evaluation at $K'_j$ gives $u_j\mid h_j$ and then $h'_j\mid h_j/u_j$.
Hence $d/h'_j$ is a multiple of $(d/h_j)\delta(X_{ij})$. Moving $i$ from $E$
to $G$ preserves the invariant.

At most $k$ steps are possible. If no slots remain, the scalar basis gives $d\in\B_{[k]}$.
Otherwise on termination every $p\in P_E$ divides at least one $h_j$.
The invariant implies \eqref{cost}, possibly with a different $j$ for each $p$.
\end{proof}

\begin{theorem}[Separated basis]\label{th:sep}
For any finite list, with no distinctness assumption, $W_E\otimes\Q$ has a basis
of integral outer products $K_j\in W_E$ such that
\[
                         h_j\in \{1\}\cup P_E\quad\text{for all }j .
\]
\end{theorem}
The assertion is stronger than bounding a common denominator by
$\prod_{p\in P_E}p$. We first give both deductions and then prove the
basis theorem in Sections~\ref{sec:points}--\ref{sec:assembly}.

\begin{proof}[Sufficiency in Theorem \ref{th:cost}, given Theorem \ref{th:sep}]
Take $E,G$ as in \eqref{cost}. For the empty list use the scalar basis $1$.
For each $j$ separately choose $X_{ij}\in\X_i$, $i\in G$, so that
$b_j=\prod_{i\in G}\delta(X_{ij})$ divides $d/h_j$.
For each $i\in G$, the product $\delta(X_{ij})X_{ij}$ together with a
simple integral basis of the pivot kernel has integral span
\begin{equation}
  \Z\delta(X_{ij})X_{ij}+\ker\alpha_i
    =\{M\in W_i:\delta(X_{ij})\mid\alpha_i(M)\}
    \supseteq \delta(X_{ij})W_i .                                 \label{eq:contain}
\end{equation}
Indeed the indicated multiple of the pivot column can be subtracted
integrally precisely under the displayed divisibility condition.
The inclusion need not be an equality. Tensoring the lists across $G$
gives $r^{|G|}$ simple matrices whose integral span contains $b_j W_G$.

Tensor each with $K_j$. For $M\in W_E$, $N\in W_G$,
\[
             d M\otimes N=\sum_j K_j\otimes\bigl(d\lambda_j(M)N\bigr).
\]
Because $b_j\mid d/h_j$ and $h_j\lambda_j(M)\in\Z$,
the bracketed terms are in $b_jW_G$. Pure tensors generate the lattice. Thus $r^k$ integral outer products suffice;
the rational flattening gives the reverse inequality.
\end{proof}

\begin{proof}[Deduction of Theorem \ref{th:oracle}]
In a single slot Theorem \ref{th:cost} says $\D_i=\B_i\cup q_i\N$:
the two choices are to keep the slot in $G$ or to pay its prime.
If $1\notin\D_i$, the only prime in $\D_i$ is $q_i$ because all generators of
$\B_i$ are squares. Necessity follows by taking $P=P_E$ in \eqref{cost}:
$G(P)\subseteq G$ (each selected slot has its prime in $P$)
and $\B_i\subseteq\D_i$.
Conversely, outside $G(P)$ discard for the moment the slots with $1\in\D_i$.
Each remaining one has $q_i\in P$. Take their separated basis.
For each dual row use the allocation of $d/h_j$ to $G(P)$ given in the
hypothesis, multiplying the corresponding one-copy decompositions.
The preceding expansion works verbatim. The discarded slots have optimal
unscaled decompositions, which can be tensored on at the end.
\end{proof}

\lead{A finite reduction.}
Write $C(P)=\prod_{i\in G(P)}\D_i$. Start with $P=\mathcal P(d)$ and delete
$p$ whenever $d/p\notin C(P)$. A deleted prime cannot belong to a feasible
subset of the current set since $C(P')\subseteq C(P)$ whenever $P'\subseteq P$.
On stabilization, test $d\in C(P)$. If this fails, every subset of
the final $P$ fails this same test by monotonicity. Otherwise the
stabilized set satisfies all requirements, including when it is empty. The sets $C(P)$ need only be formed on divisors
of $d$. If all factors of $d$ belong to every programming set then no designated
prime is available and \eqref{cost} recovers the product law of \J{60}.

\begin{lemma}[Pair certificate]\label{lem:pairs}
Let $B$ be a square integer matrix. Suppose there are pairwise disjoint pairs
of columns, each labelled by a prime, such that the columns of a pair are
nonzero and proportional modulo its label. If $|\det B|$ equals the product
of the labels, counted by pairs, then the inverse row denominators are $1$
on unpaired indices and exactly the label on either index of each pair.
\end{lemma}
\begin{proof}
For a pair $b_j\equiv c b_i\bmod p$, $p\nmid c$, replace $b_j$ by
$(b_j-cb_i)/p$. Disjointness permits all replacements simultaneously.
After ordering the pairs first, the original matrix factors as
\begin{equation}
 B=U\,\operatorname{diag}\left(
 \left(\begin{smallmatrix}1&c_\nu\\0&p_\nu\end{smallmatrix}\right)_{\nu},
 I\right), \qquad U\in\operatorname{GL}_n(\Z),                     \label{eq:pairfactor}
\end{equation}
where $n$ is the size of $B$ and the diagonal notation denotes one block
per pair. Indeed $U$ is integral with determinant of absolute value one.
The inverse block has rows $(1,-c_\nu/p_\nu)$ and $(0,1/p_\nu)$.
Right multiplication by $U^{-1}$ preserves each row's least denominator:
one inequality follows from integrality, and the other by multiplying back
by $U$. Equal labels in different blocks therefore do not accumulate.
Only the original columns need be simple.
\end{proof}

\lead{Why neither condition can be dropped.}
The columns $e_1,e_1+3e_2,e_1+7e_3$ have determinant $21$ and two
congruences sharing a column, but their first inverse row has denominator
$21$. Also, a single pair $e_1,e_1+9e_2$ labelled $3$ gives denominators
$9,9$: divisibility of the determinant by the label product is not enough.

\secx{Three coordinates in one slot}\label{sec:points}
Use $p$ for the designated prime of this slot. Our coordinate basis is
$(D,Z,O,\F)$ where $Z,O$ share a right vector and $\F$ consists of simple
matrices. The choices of $D,\F$ will be delayed. We give the details to
distinguish actual coefficient readout from evaluation of an arbitrary entry.

\lead{Readout.}
In the first-pivot kernel basis choose a slack column $s_0$ from the pair
belonging to the tie of the literal zero wire $z_{\rm lit}$ with its transpose.
Choose $Z,O$ to be units in this column in two different slack rows outside that
pair. Let $w$ be an ordinary wire to be chosen; let $h_5$ store $ev_5$ in the
second clause of the first main branch, and $h_1$ store its extra tag $H_1$.
Let $i,l$ denote terminal copies of $Z_{\rm tag}^{\kappa},Z_{\rm tag}^\kappa H_1$
from the first system, using $\kappa$ for the degree bound in \J{28}.
On the original basis consisting of $D_a$ and the simple kernel basis define
$f$ by values $1$ on $Z$ and all ordinary-row units $E_{v,s_0}$,
and values $\lambda,\eta,\xi,\zeta$ on the units at
\[
                       (w,w),\quad(h_5,0),\quad(h_1,0),\quad(i,l).
\]
Set the other values to zero. These four units exist: product inputs are
distinct, the stored wires are not restricted border cells, and the terminal
copies are unused as inputs. None was replaced in the second-system completion.
Subtract the appropriate multiple of the same-row $E_{v,s_0}$ from each
of the four units, then subtract $Z$ from each $E_{v,s_0}$. These are unimodular
shears preserving simplicity, even with repeated row labels. Now $f$ reads the
$Z$ coordinate.

On a first-system point or a multiple thereof the three replacement coefficients
of the second-system completion vanish by its pivot and two terminal readings.
The only ordinary corrections touching $s_0$ come from the two tied cells of
$z_{\rm lit}$, both zero. The remaining paired diagonal there vanishes as well.
Thus the original coordinates at $Z,O,E_{v,s_0}$ vanish and the four adjustable
coordinates are precisely the indicated entries. Choose an integer lift $\mu$
of the common normalized residue at $(w,w)$ and put $D=D_a+\lambda\mu Z$.
The projected coordinates of a cleared point $P$ with pivot $a$ are
\[
             (a,p x,0)^\tr,\qquad
 x=(f(P)-\lambda\mu a)/p,\quad L(P)=(P_{ww}-\mu a)/p .
\]
Both quantities are integral for the points below.
Here $f$ is the functional before replacing $D_a$; after this final
change the new $Z$ coordinate is $f-\lambda\mu\alpha$.
The reference vector $D$ need not be simple. The other three adjustable
entries vanish modulo $p$ after normalization, since their stored
variables or terminal values vanish there. This also proves the asserted
integrality of $x$.

\lead{A special point.}
Use the first extra choice of \J{28}, clearing each vector by $m_1^\kappa$.
Here $m_1=e-1$, $Z_{\rm tag}=p/m_1$, $H_1=p$, and $v_5=0$. We get
\begin{equation}
        a_*=m_1^{2\kappa},\qquad
        x_*=\lambda L(P_*)+\xi a_*+\zeta p^{2\kappa},
        \qquad (a_*,p)=1 .                                        \label{special}
\end{equation}
\lead{Ordinary points, with simultaneous prescribed coincidence.}
Given any infinite set of primes $\mathcal I$ and any finite set $\mathcal T$,
take a sufficiently large $\rho\in\mathcal I$ avoiding $\mathcal T$, the
programming set, and the fixed exceptional primes of this slot.
For every odd $\ell$ with $1\le\ell<\rho/2$ put
\[
 (v_5,v_6,v_7,v_8)=(\ell,0,0,0)/\rho,\qquad
             \sum_{\nu=1}^4(\rho v_\nu)^2=(\rho^2-3\ell^2)/2 .
\]
The right-hand side is a positive integer, so four squares suffice.
In the second clause, the tests (5.4)--(5.5) of \cite{J} admit integral
auxiliary witnesses for these inputs; see the arithmetic check in
Section \ref{sec:arith} below. The only denominator prime is $\rho$, and it
really occurs in $ev_5$. Choose $w$ attaining the maximum denominator $\rho^H$,
$H\ge1$. Clear each vector by that power. With $R=e/p$,
\begin{equation}
             a=\rho^{2H},\qquad
             x=\lambda L(P)+\eta R\,a\ell/\rho,\qquad
             \rho\nmid L(P).                                      \label{ordinary}
\end{equation}
Indeed $P_{ww}$ is a unit modulo $\rho$.

For each $\ell$ choose one such point and record $w$ and the residues of
the \emph{entire} normalized matrix $P/a$ at all primes in $\mathcal T$.
The number of records is bounded independently of $\rho$:
there are finitely many wires, and over each finite residue field there
are only finitely many matrices of the fixed size. Reduction of $P/a$
is legitimate since its denominator is a power of $\rho$.
Neither the wire selection nor this reduction uses the four parameters.
At each prime keep a largest class, then pass to an infinite subset $\mathcal I'$
where the record is fixed. There is a constant $\epsilon>0$ leaving at
least $\epsilon\rho$ choices of $\ell$ at every retained prime.
For example, if there are at most $M$ records, one may take
$\epsilon=1/(5M)$ after discarding finitely many primes, since there
are at least $\rho/5$ allowed odd numerators.
For any later choice of $\lambda\ne0$, \eqref{ordinary} ensures $\rho\nmid x$
except possibly at the finitely many divisors of $\lambda$.
The two parameters $\xi,\zeta$ in \eqref{special} do not affect any ordinary point.

\secx{Induction on the retained slots}\label{sec:induction}
For $s$ slots with three retained coordinates let $N=3^s$. Index the rows by
words in $D,Z,O$. Let $\Hy_s$ be the integral coordinate submodule on the pure
$Z,O$ words, and $o=O^{\otimes s}$. A hat denotes a full matrix before projection.
Every nonzero vector of $\Hy_s$ has a canonical integral simple lift:
all these words have the same right vector. We do not require their linear
combination to factor across slots.

Construct $N$ integral simple matrices $\widehat K_j$ with projected matrix
$K=[K_1|\cdots|K_N]$ satisfying these invariants:
\begin{enumerate}
\item There are disjoint pairs of column indices labelled by designated primes.
In each pair the \emph{full matrices} are nonzero and proportional modulo its
label. The product of the labels is $|\det K|$.
\item One unpaired column, indexed by $\omega$, is exactly $\widehat o$.
\item No row of $K^{-1}$ vanishes identically on $\Hy_s$.
\item An infinite set of primes is available simultaneously in all retained slots:
at each such prime $\rho$ each slot has an ordinary point projecting to
$(\rho^{2H},q_i x,0)^\tr$ with $\rho\nmid q_i x$.
\end{enumerate}

For $s=0$ use $K=(1)$ and all primes. At an extension let the new designated
prime be $p$, possibly equal to one or more old labels. Use the old reserve
set as $\mathcal I$ and the old designated primes as $\mathcal T$ in Section
\ref{sec:points}. Fix the new $w$, $\epsilon$, $\mathcal I'$ and the special
point, but not yet the four readout coefficients.

\lead{An extra column.}
Choose an integral functional $b$ on $\Hy_s$ with $b(o)=1$, nonzero on each
coordinate vector of $\Hy_s$ and on every $K_j$ lying there. This avoids
finitely many proper affine hyperplanes. Take $\Delta$ a common positive
multiple of $|\det K|$ and all old and new designated primes. Choose
\[
 X_*=o+\Delta y,\quad y\in\ker b,\qquad
 X=[K\mid X_*],\qquad u=\binom{K^{-1}X_*}{-1}
\]
with every coordinate of $u$ nonzero. Indeed any row of $K^{-1}$ vanishing on
$\ker b$ is a nonzero multiple of $b$ on $\Hy_s$ by (iii); the other rows each
exclude a proper affine hyperplane. The integral points of a free module
are not covered by finitely many such hyperplanes, by the polynomial identity
principle. The vector $u$ is integral since $K^{-1}o$ is a coordinate vector and $\Delta K^{-1}$ is integral
by the adjugate formula. We have $Xu=0$ and
$\widehat X_*\equiv\widehat o\bmod p$ for the canonical lift.
For $j\le N$ use $\widehat X_j=\widehat K_j$.

\lead{The lower columns.}
Form an $N$ by $N-1$ matrix $Y$. Start with the columns $e_\nu-b(e_\nu)o$
for pure words $\nu\ne O^s$. For each word $\sigma$ containing $D$, choose
a distinct old reserve prime $r_\sigma$. In all its $D$ positions insert
ordinary points at that same prime and leave the other letters unchanged.
The projected column $Y_\sigma$ has leading entry a positive power of $r_\sigma$
at $\sigma$; every other entry has strictly fewer $D$'s.
Modulo $r_\sigma$ it is a nonzero multiple of the pure word obtained
by replacing all $D$'s by $Z$'s.

Choose the $r_\sigma$ to avoid the designated primes and all prime divisors
of $\det K$, the $u_j$, $R,a_*$, the pure coordinate readings of $b$ and
the nonzero entries of $K$. Also require $\sum_\sigma 1/r_\sigma<\epsilon/2$.
All quantities in those conditions have already been fixed. Put
\[
 v(w')=\det[w'\mid Y],\quad V=v(o),\qquad c_j=u_jv(X_j)
                                 \quad(j=1,\ldots,N,*) .
\]
By triangularity $|V|$ is the product of the leading entries of the nonpure
columns and $v|_{\Hy_s}=Vb$. In particular $c_*=-V$.
In the initial case $Y$ is empty, $v$ is the identity and $V=1$.
For later steps, the restriction formula follows because $v$ annihilates
the pure kernel columns while its value on $o$ is $V$.

\lead{Nonvanishing cofactors.}
Fix a nonpure word $\sigma$ and reduce modulo $r_\sigma$. The column
$Y_\sigma$ reduces to a nonzero multiple of a pure word on which $b$
is nonzero. Together with the columns for $\ker b$ it therefore spans the
pure subspace. At every lower nonpure level, the other columns have unit
leading coefficients since the reserve primes are distinct. Proceeding
from low to high shows that every coordinate unit below the level of
$\sigma$, and every other unit on that level, lies in the column span of
$Y$. Adjoining $e_\sigma$ then allows the same elimination on all higher
levels. Hence $v(e_\sigma)$ is a unit modulo $r_\sigma$.

For any nonpure $K_j$, take $\sigma$ with a nonzero coefficient at the
highest level occurring in $K_j$. All other terms just described are
annihilated by $v$ modulo $r_\sigma$, whence
\begin{equation}
       v(K_j)\equiv (K_j)_\sigma\,v(e_\sigma)\not\equiv0
                                      \pmod{r_\sigma}.            \label{eq:minor}
\end{equation}
For pure $K_j$ use $v(K_j)=Vb(K_j)\ne0$. This proves $c_j\ne0$ for every
index, including $*$ since $c_*=-V$.

A different quantifier is needed for choosing the new numerators. For
\emph{each} $r_\sigma$, the functional $v$ is nonzero there, $K$ is
invertible, and all $u_j$ are units. Consequently
\begin{equation}
 \text{for every } r_\sigma\mid V\text{ there exists }j\le N
                   \text{ with }c_j\not\equiv0\pmod{r_\sigma}.    \label{cf}
\end{equation}
No assumption that every word occurs at the highest level of some
column is needed.

\lead{The extended matrix.}
Take an ordinary new-slot point $P_j$ for each $j\le N$ and use $P_*$ for
the last index. Write $a_j,x_j$ as in \eqref{special}--\eqref{ordinary}.
In the new rows $D,Z,O$, the projected matrix is
\begin{equation}
 K'=\begin{pmatrix}
       (a_j X_j)_j&0&0\\
       (p x_j X_j)_j&Y&0\\
       0&0&K
     \end{pmatrix}.                                                \label{extended}
\end{equation}
Its three column groups lift to $\widehat X_j\otimes P_j$,
$\widehat Y_\nu\otimes Z$, $\widehat K_j\otimes O$, respectively.
There are $N+1,N-1,N$ columns. The relation $Xu=0$ is used only
in projected coordinates; no such identity in the full module is assumed.

To evaluate the determinant, divide the first-group columns over $\Q$
by their respective $a_j$. Subtract from the star column the combination
of the ordinary columns with coefficients $u_1,\ldots,u_N$. Its top
block becomes zero and its middle block becomes
$-p\sum_j u_jx_j X_j/a_j$, where the sum includes $u_*=-1$.
Taking the determinant against $Y$ applies the functional $v$ to this
column. There is a factor $\det K$ at both ends. Restoring the removed
scalars gives
\begin{equation}
 \det K'=\pm p(\det K)^2 F,\qquad
 F=\sum_{j\in\{1,\ldots,N,*\}} c_jx_j\prod_{l\ne j}a_l .            \label{det}
\end{equation}
The product omits exactly one index from the same index set. These
rational operations are used only for the determinant.

\lead{Choosing the numerators.}
Let $y_\nu^\vee$ be the dual row for $Y_\nu$ in $[o\mid Y]$. Choose distinct
sufficiently large $\rho_1,\ldots,\rho_N\in\mathcal I'$ avoiding the designated
primes, all $r_\sigma$, the prime factors of $a_*,V,R,c_j,u_j$ and the
numerators and denominators of every nonzero $y_\nu^\vee X_j$.
Choose an allowed numerator $\ell_j$ at each $\rho_j$ so that
\begin{equation}
                    \sum_{j=1}^N c_j\ell_j/\rho_j\not\equiv0
                           \pmod{r_\sigma}\qquad\text{for all }\sigma .
                                                                    \label{avoid}
\end{equation}
Choose in order. For each $r_\sigma$ impose a single forbidden residue only
at the last index with $c_j$ nonzero there, which exists by \eqref{cf}.
At any index at most $\rho_j\sum_\sigma 1/r_\sigma+\#\{\sigma\}<\epsilon\rho_j$
integers are excluded for sufficiently large $\rho_j$. This works without knowing
the exponents $H$ in advance and preserves every old residue condition.

\lead{Solving the primitive linear form.}
Put $A=\prod_{j\le N}a_j$, excluding $a_*$. The four-parameter
integer linear form in \eqref{det} has the following three-parameter form:
\begin{align*}
 F&=C_\lambda\lambda+C_\eta\eta-VAz,\qquad
             z=a_*\xi+p^{2\kappa}\zeta,\\
 C_\lambda&=\sum_{j\in\{1,\ldots,N,*\}}c_jL(P_j)\prod_{l\ne j}a_l,\qquad
 C_\eta=R a_* A\sum_{j\le N}c_j\ell_j/\rho_j .
\end{align*}
Here $z$ is unrestricted because $(a_*,p)=1$. The expression for $C_\eta$
is integral since $\rho_j\mid a_j$. At $\rho_j$ the only surviving term
of $C_\lambda$ is $c_j L(P_j)\prod_{l\ne j}a_l$, a unit by
\eqref{ordinary}. At each $r_\sigma$ the coefficient $C_\eta$ is a unit
by \eqref{avoid}. These cover all prime factors of $A$ and $V$, respectively,
so
\[
             \gcd(C_\lambda,A)=\gcd(C_\eta,V)=\gcd(A,V)=1.
\]
In particular the coefficient vector is primitive. To make the determinant
exact, rather than just prescribe its prime support, choose
\begin{equation}
 \begin{aligned}
  \lambda=Vn,&\qquad VC_\lambda n\equiv 1\pmod A,\\
  \eta=Am,&\qquad AC_\eta m\equiv 1\pmod{|V|}.
 \end{aligned}                                                     \label{eq:crt}
\end{equation}
If $|V|=1$ take $m=0$. The integer $C_\lambda\lambda+C_\eta\eta-1$ is
divisible by both $A$ and $V$, hence by $VA$. Set $z$ equal to its quotient
by $VA$ and solve for $\xi,\zeta$ by B\'ezout. Thus $F=1$.
Since $A>1$, $\lambda\ne0$. Moreover
$x_j\equiv\lambda L(P_j)\not\equiv0\pmod{\rho_j}$ for $j\le N$,
as $\rho_j\mid a_j/\rho_j$.

Only now do we fix the new coordinate basis. The other inputs to this
calculation were determined in order: the residue class of points and its
density, then $b,X_*,u$, then $Y$ and its cofactors, then the $\rho_j$
and finally the allowed numerators. None required knowledge of the new
readout parameters. Removing the finitely many prime divisors of $\lambda$
from $\mathcal I'$ preserves the reserve property in every retained slot.

\lead{No inverse row disappears.}
For the last column group, (iii) holds by the old inverse on
$\Hy_s\otimes O$. For both other groups solve \eqref{extended} with the pure
right-hand side $(0,o,0)^\tr$. Write the first and middle groups of solution
coefficients as $\gamma_j,\theta_\nu$. The first block gives
$a_j\gamma_j=C u_j$. Apply $v$ to the second block, then use $F=1$:
\[
          p C\sum_j c_j x_j/a_j=V,\qquad C=V A a_*/p .
\]
All $\gamma_j$ are nonzero. Applying $y_\nu^\vee$ instead yields
\[
                \theta_\nu=-V\sum_j u_j x_j
                            (y_\nu^\vee X_j)\prod_{l\ne j}a_l .
\]
Choose any $j\le N$ with $y_\nu^\vee X_j\ne0$, possible by invertibility of $K$.
Modulo $\rho_j$ the rational coefficients are integral, and just that
summand survives and is a unit. Hence $\theta_\nu\ne0$, proving (iii).

\lead{Pairs in the full module.}
Let $\widehat K_j\equiv c\widehat K_i\pmod t$ be an old pair with $t\nmid c$.
It gives a pair in the last group upon tensoring with $O$. Since the
\emph{whole} normalized matrices $P_i/a_i,P_j/a_j$ have the same residue
at $t$, the first group satisfies
\begin{equation}
 \widehat K_j\otimes P_j\equiv
 c a_j a_i^{-1}(\widehat K_i\otimes P_i)\pmod t.                 \label{eq:fullpair}
\end{equation}
Both pivots are units at $t$ and the normalized pivot is one; thus neither
tensor is zero modulo $t$. For the new pair the first-group indices are
$\omega,*$. Here $\widehat X_\omega=\widehat o\equiv\widehat X_*\bmod p$.
Using the common designated-prime reduction of \emph{all} normalized points,
including the special one, gives
\[
 \widehat X_*\otimes P_*\equiv
 a_*a_\omega^{-1}(\widehat X_\omega\otimes P_\omega)\pmod p .
\]
Again both sides are nonzero. It is immaterial if an old $t\ne p$ divides
$a_*$: no old pair uses the star column. Splitness ensures that all these
ambient congruences hold in the slice lattice itself.

The old column $\omega$ was unpaired, so this new pair is disjoint from
both copies of every old pair, even if $p=t$. The label product is
$p|\det K|^2=|\det K'|$. The last group's $\widehat o\otimes O$ remains
unpaired, as required at the next step. This completes the induction.

\lead{A test for a spurious lifting argument.}
To see why a congruence of projected columns would not suffice, take
primes $p,t$, possibly equal, and an integer $s$. For
\[
 B(s)=\begin{pmatrix}
 1&1&0&0\\0&p&0&0\\0&0&1&1\\0&s&0&t
 \end{pmatrix}
\]
the two diagonal blocks have the desired pairs and $\det B(s)=pt$.
But in $B(s)x=y$ one has $x_4=y_4/t-sy_2/(pt)$. Its denominator
as a linear functional is $pt/\gcd(p,s)$, giving $p^2$ if $s=1$ and
$p=t$. The full first pair requires $p\mid s$, exactly the extra condition
needed here. This is a lattice example, not another encoded pencil.

\secx{Assembly in the unprojected module}\label{sec:assembly}
\begin{proof}[Proof of Theorem \ref{th:sep}]
Process the slots in order. At each prefix carry the induction data on the
retained slots. First perform the extension just proved to determine the
coordinate basis $(D,Z,O,\F)$ of the next slot. Take either the entire
three-coordinate summand, passing on the extended data, or one particular
column of $\F$, passing on the unextended data. Use a separate branch for
every such column. The resulting reference basis is integral: at each step one takes
a direct sum of a rank-three summand and $r-3$ rank-one summands, then
may choose suffix bases independently inside these summands. Along a
retained branch the earlier coordinate choices never change.

At a leaf with $s$ retained slots use its $3^s$ \emph{full} matrices tensored
with the selected simple columns in all omitted slots. These are integral
outer products. Order branches lexicographically with retention first.
The resulting square matrix of size $r^{|E|}$ is block lower triangular:
consider the coordinates of a column from a later branch in an earlier one.
At the first differing slot both branches use the same local basis. The
later branch fixes one complement column, while the earlier one retains
the three-dimensional summand or fixes a different complement column.
Thus its coordinate projection is zero, irrespective of suffix choices.
This argument does not assume slotwise factorization of a retained column.

On a diagonal block, the fixed complement factors all have coefficient
one and the remaining coordinates are precisely the retained projections.
Thus the diagonal blocks are the matrices $K$.

All pairs persist, since the omitted factors are integral basis elements
and are nonzero modulo every prime by splitness. Indices from different
leaves are disjoint. The determinant in absolute value is the product of all
labels, so Lemma \ref{lem:pairs} applies in the full module.
\end{proof}

As a count check, for a list of $h$ slots, slot $i$ creates in total
$(r-2)^{i-1}(r-1)^{h-i}$ pairs.
Indeed, a slot before $i$ has $1+(r-3)$ branches, while a subsequent
slot makes two copies in the retained branch and one in each of the
$r-3$ other branches. Thus the determinant valuation at a repeated prime may be large although
the corresponding valuation of each dual row is at most one.

\lead{The whole exponent set.}
For any nonempty set $P$ of designated primes the contribution of that set to
Theorem \ref{th:oracle} is $\bigcap_{p\in P}p C(P)$. For such $P$ the
test at one is automatic by upward closure. This is the upward
closure of
\[
                      \left\{\lcm_{p\in P}(p b_p):\
                                  b_p\in C(P)\ \text{for each }p\right\}.
\]
Take the union over $P$, including $C(\varnothing)$ separately. No other prime is needed
in this union by the necessity proof of Theorem~\ref{th:oracle}.
In exponent
coordinates this means coordinatewise maxima of independently chosen shifted
allocations, followed by upward closure. It is not in general a single
simultaneous allocation.

\secx{An arithmetic generator formula}\label{sec:generators}
One may eliminate all rank predicates from the answer. Let $F_{i,h}$ denote the
linear forms on the ordinary block in \cite{J}, Section 6.1, \emph{before}
the slack variables. Define a set of positive integers by the single-slot circuit:
\[
 \mathcal M_i=\left\{m\in\N:\ \exists z\in\Z^{d_0},\
 z_u=m,\ z_\iota=e_i m,\ z_j=0,\ F_{i,h}(zz^\tr)=0\text{ for every }h\right\}.
\]
Here $u,\iota,j$ are the unit, parameter and selector indices, and $e_i$ is the
encoded parameter. Dividing the ordinary vector by $m$ gives exactly a first-system
point, including the possible extra choices; fill in the remaining entries by the
normalized boundary rules. Conversely a normalized point gives such a vector
at its least common vector denominator. Thus $\B_i$ is generated for
divisibility by $\{m^2:m\in\mathcal M_i\}$.

Once a prime occurs in $P_E$, one can move \emph{every} slot with that prime
into $E$: this only relaxes the conditions in \eqref{cost}. Put
$Q=\{q_1,\ldots,q_k\}$. For a set of positive integers write $\uparrow$
for its closure under taking multiples. The complete law is
\[
 \boxed{\displaystyle
 \D(L)=\uparrow\!\bigcup_{P\subseteq Q}
 \left\{\lcm_{u\in P\cup\{1\}}
      \left(u\prod_{i:\ q_i\notin P}m_{iu}^{\,2}\right)
       :\ m_{iu}\in\mathcal M_i\right\}.}
\]
The choices for distinct $(i,u)$ are independent. This is a finite union of
operations on the individual circuits, not an invocation of their program
records at primes for which the recording theorem need not hold.
For a set $U$ of primes, the analogous set of positive multipliers
attaining the same bound over $\Z[1/p:p\in U]$ is obtained by deleting
every prime factor from $U$ from each generator
before taking upward closure. Indeed a localized decomposition can always be
cleared by a single integer supported on a finite subset of $U$:
only finitely many entries occur. Conversely, multiplying by such an
integer is invertible in the localization. This proves the assertion
generator by generator.

\lead{Repetitions.}
Write $T^{[h]}$ for the grouped product of $h$ copies of $T$.
In particular $\D(T^{[h]})=\B_T^h\cup q\N$ for one slot with designated prime $q$.
For any fixed finite nonempty support $S$, let $\mathcal E_S$ denote the
corresponding feasible exponent sets and put
$B=\sum_{i:q_i\notin S}\mathcal E_S(T_i)$, taking the entire nonnegative integer
orthant for the empty sum. With $\chi$ the indicator of $Q\cap S$ we have
\[
        hB+\chi\ \subseteq\ \mathcal E_S(L^{[h]})\ \subseteq\ hB
\]
where $hB$ denotes the $h$-fold Minkowski sum. The right inclusion follows
because slots with unavailable designated primes cannot enter $E$.
For the left inclusion pay each available designated prime once for all copies.
Thus for any nonnegative price vector the excess over $h$ times the minimum
price on $B$, when nonempty, is bounded by the price of $\chi$, independently of $h$. Indeed the minimum on $hB$ is $h$ times the
minimum on $B$ by additivity; the translation by $\chi$ adds exactly its
own price. Existence of minima for nonempty sets follows from the finite
set of minimal elements in a finite-dimensional nonnegative integer orthant.
\secx{Arbitrarily many incompatible allocations}\label{sec:incomp}
We show strictness within the encoded family, not just for hypothetical
upward-closed sets.
For clarity, the following is the precise use of the programming result.
In a slot programmed on $S$, prescribe a monotone family of computably
enumerable output relations indexed by the subsets of $S$. The first system
uses these relations; the second system can be fixed arbitrarily. For a set
$U\subseteq S$ of odd primes, the successful multipliers supported on $U$
are generated, by \cite[Theorem~15.1]{J}, by the record costs
\[
             \prod_{p\in V}p^{\,2L_0(4(1+|o|)-v_p(e))},
             \qquad V\subseteq U,\quad o\text{ accepted on }V .
\]
Here $L_0$ is the fixed power-chain exponent in \cite[Section~5.8]{J}.
We will use only output zero. Since $q\notin S$ the costs on $U$ are
also the costs in $\B$ by Theorem~\ref{th:cost} for one slot.
Every odd member of $S$ is prime to $e$ by \cite[Section~5.1]{J},
so a recorded prime has exponent $a=8L_0$. A slot with no records
fails at $1$ even when no positive power of a programming prime is used.
The constructions below prescribe programming sets successively; they
do not assume a free choice of the designated prime.

\begin{prop}\label{prop:incomp}
For every $s\ge2$ there is an encoded list and a divisibility-minimal
successful scalar $d$ for which every valid choice in \eqref{cost} uses $s$
distinct designated primes. A single remaining slot needs $s$ different
minimal costs, with no common witness for any two of the prime tests.
\end{prop}
\begin{proof}
Choose $A_1,\ldots,A_s$ successively with no first-system records and
with all earlier designated primes in the next programming set. The resulting
designated primes $p_i$ are distinct. Write $P=\{p_1,\ldots,p_s\}$,
$a=8L_0$ with $L_0$ the readout exponent of \cite{J}, Section~5.8,
and take $m=a/2+1$ copies of each $A_i$.

Append one slot $C$ programmed on $P$ to accept precisely output zero
when at least $s-1$ primes are present, and no outputs otherwise.
Its designated prime is outside $P$. All $p_i$ are odd and do not divide
the parameter of $C$. By \J{60} the minimal costs of $\B_C$ on $P$ are
$b_i=\prod_{j\ne i}p_j^a$. Set $d=\prod_i p_i^a$.
With all copies of $A_i$ in $E$, each $d/p_i$ admits the witness $b_i$.

Conversely suppose $d'\mid d$ satisfies \eqref{cost}. The slot $C$ must
remain in $G$. If some $p_i$ is missing from $P_E$, all $m$ copies of $A_i$
remain there as well. Each of their normalized denominators is a nontrivial
square and uses at least two prime factors counted with multiplicity.
Slot $C$ already uses $a(s-1)$ factors, leaving at most $a<2m$.
Hence $P_E=P$. For each $i$ the only possible minimal cost for $C$ at
$d'/p_i$ is $b_i$. For any $j$ choose $i\ne j$; the cost $b_i$ forces
$v_{p_j}(d')\ge a$. Thus $d'=d$. No $b_l$ divides
$d/(p_i p_j)$ for $i\ne j$, excluding any shared witness.
\end{proof}

\lead{Strict auxiliary containment.}
Let $Z$ denote the product of all the copies of the $A_i$ above.
Then $d\in\D(C\bo Z)$, but $d\notin\D(C)\D(Z)$.
Indeed paying $b_i$ for $C$ leaves at most $p_i^a$. A block of $m$ copies
having a different designated prime would have to pay at least $2m>a$
units of exponent by \eqref{cost}. Since $C$ is programmed on $P$ and
$Z$ has split third slices, this is a strict case of the first inclusion
in Theorem 15.4 of \J{64}, outside its least-element hypothesis.
\secx{Beyond a common denominator}\label{sec:profile}
Let $H$ be any nonzero integral tensor with split third slices.
For a finite set $J\subseteq\N$ closed under taking divisors, let $\Phi_H(J)$
mean that its rational slice space admits a basis of integral outer products
whose individual dual row denominators, on the integral slice module, all belong
to $J$. Write $\downarrow S$ for the divisor closure of $S$, and
$\downarrow d$ for the set of divisors of $d$. Thus $\Phi_H(\downarrow d)$
just means $d\in\D(H)$.

\begin{theorem}[Row denominator criterion]\label{th:profile}
Let $Q=\{q_i:1\le i\le k\}$ and $G_P=\{i:q_i\notin P\}$. Then
\[
 \boxed{\quad \Phi_L(J)\ \Longleftrightarrow\
 \exists P\subseteq Q\cap J\quad
 \forall u\in P\cup\{1\}:\quad (u\B_{G_P})\cap J\ne\varnothing .\quad}
\]
One can equivalently range over all prime subsets of $J$ and
replace $\B_{G_P}$ by $C(P)$ from Section~\ref{sec:intro}.
\end{theorem}
\begin{proof}
Use the descent of Theorem \ref{th:cost}, maintaining instead
\[
               \forall j\quad\exists b_j\in\B_G:\quad h_j b_j\in J.
\]
Indeed $h'_j\delta(X_{ij})\mid h_j$, so multiply $b_j$ by $\delta(X_{ij})$.
On termination each surviving prime $p$ divides some $h_j$,
so $p b_j$ belongs to $J$ by downward closure. In particular $p\in J$.
Any remaining basis element gives the test for $u=1$, also when the
remaining lattice is the scalar lattice.
Moving all slots with those primes into $E$ only relaxes the conditions.

For the reverse implication choose $b_u\in\B_{G_P}$ with $u b_u\in J$.
For each separated basis element $K_j$ with $h_j=u$, take an inner basis
$(B_{j,l})_l$ of integral outer products whose span contains $b_u W_{G_P}$.
The dual rows of the combined basis $K_j\otimes B_{j,l}$ are exactly
$\lambda_j\otimes B_{j,l}^\vee$, as is seen by evaluation, even though the inner
basis depends on $j$. Their denominators divide $u b_u$. For the one-copy
variant argue as in Theorem \ref{th:oracle}, using the one-copy decompositions
to form the inner bases.
\end{proof}

In the construction of a smaller feasible set, take the divisor
closure of the chosen $u b_u$. If $P\ne\varnothing$, reuse the witness
of any one $p$ for $u=1$; its cost divides $p b_p$.
Every feasible $J$ therefore contains a feasible divisor-closed subset with at
most $\max(1,|Q\cap J|)$ maximal elements.

\lead{Sharpness.}
In Proposition \ref{prop:incomp} take $J=\downarrow\{p_i b_i:1\le i\le s\}$.
Then $\Phi_L(J)$ holds. For any feasible divisor-closed $J'\subseteq J$ the
same counting argument forces selection of every $p_i$, since every element of
$J'$ divides $d$. Only a multiple of $b_i$ is available for the $i$-th test.
Thus $p_i b_i\in J'$ for every $i$, forcing $J'=J$.
Every basis subject to $J$ uses all $s$ incomparable maximal denominators,
although none of them is a successful scalar.

\lead{Eliminating slots in the presence of an arbitrary auxiliary tensor.}
Let $Z_0$ be any nonzero integral tensor with split third slices, and
$I$ any family of slots with $q_i\notin J$ for every $i\in I$.
Write $H$ for the product of the remaining slots and $Z_0$. Put
\[
          J:\B_I=\{h\in\N:\ \exists b\in\B_I,\ hb\in J\}.
\]
This is again closed under taking divisors. We have
\[
             \Phi_{L\bo Z_0}(J)\ \Longleftrightarrow\ \Phi_H(J:\B_I).
\]
Indeed peel off the slots of $I$ one at a time: their primes cannot divide
any of the current row denominators. The proof of Theorem \ref{th:profile}
uses only splitness of the remaining module at each such step. Conversely
adjoin the inner bases corresponding to the choices of $b$, row by row.
In particular if none of the $q_i$ divides $d$ then
\[
 d\in\D(L\bo Z_0)
 \quad\Longleftrightarrow\quad
 \Phi_{Z_0}\left(\ \bigcup_{\substack{b\mid d\\ b\in\B_{[k]}}}
                               \downarrow(d/b)\right).
\]
This gives an exact replacement for the two containments in \J{64}
in terms of a predicate only on the auxiliary tensor. If the set of admissible $b\mid d$ has a least element under
divisibility, the union reduces to one divisor set. In general one cannot
pull the union outside the predicate: the preceding sharpness example
gives a union of principal down-sets which is feasible even though none
of the individual down-sets is. This assertion concerns $\Phi$, not a rule
expressing every auxiliary spectrum in terms of scalar data alone.

\secx{Exterior primes and decidability}\label{sec:decision}
In one slot let $S$ be its programming set. Write $c_t=2(4-v_t(e))\in\{6,8\}$
for a prime $t$. Let $D_0\ge1$ bound the total formal degree of every wire
in all stored inputs, including the appended power chains, treating the integer
parameter as a coefficient. It is independent of the encoding.

\lead{Low exponents.}
If $m_1^2\nmid b$, $m_2^2\nmid b$ and $v_t(b)<c_t$ at every $t\notin S\cup\{q\}$,
then
\[
                  b\in\B\quad\Longleftrightarrow\quad
                      \prod_{t\in S}t^{v_t(b)}\in\D(T).
\]
Indeed an extra choice stores $e/m_i$ with $(e,m_i)=1$. In the main alternative
a pole of a main variable $v$ requires an exponent of at least $c_t$ because
$ev^4$ is stored and is squared on its diagonal. This storage rule includes
the test witnesses, excepting the three outer flags, which are zero or one.
All points are integral at $q$. Hence the entire point is integral outside
$S$; conversely $q\notin S$ so the one-copy law suffices. The right-hand side
can be read from the record formula of \J{60}.

\lead{High exponents.}
For all $t\notin S\cup\{q\}$,
\[
                          t^{c_tD_0}\in\B .
\]
For odd $t$ use the construction of Section~\ref{sec:points} with numerator
one, without the later selection of a residue class.
Even if $t\mid eb_0$, with $b_0$ the Pell coordinate, the first target
of (5.4) in \cite{J} is a unit square there: there are three powers of $e$ or
at least three powers of $t$ in $b_0$ by \J{19}. For $t=2$ use the third
clause with $y=1/2$ and $(e-14)/16$ integral. As in Section \ref{sec:arith},
the auxiliary coordinates can be chosen integral. The stored input denominators
divide $t^{4-v_t(e)}$, giving the bound by the degree and the outer product.
Thus at any prime $t$ outside the union of all programming sets,
$t^{8kD_0}\in\D(L)$, since slots with $q_i=t$ may simply pay $t$.

\lead{Undecidability with a fixed mixed scalar.}
Integer tensor rank is already known to be undecidable
\cite[Theorems~2--3]{Shitov}. The point here is the conjunction of the
following promises. Even under them, no decision algorithm on the actual encoded
tensors can test $d\in\D(L)$ in general:
\begin{itemize}
\item the list length and $d$ are fixed, and several designated primes divide $d$,
with repetitions among the slots;
\item every individual tensor fails at $1$ and succeeds at $d$;
\item every proper divisor of $d$ fails on the whole list, and a simultaneous
allocation after paying all selected primes at once always fails.
\end{itemize}
Use Proposition \ref{prop:incomp} with $s=2$, fixing the slots $A_i$ and
the scalar. Vary only $C$ on machine input $x$. Let it accept output zero
unconditionally on the full set, never on the empty set and on either singleton
exactly if the machine halts. This is a monotone computably enumerable family,
so the encoding is effective independently of halting. If it halts we recover
Proposition \ref{prop:incomp}. Otherwise the only minimal cost of $C$ on this
support is $d$ itself. Since $C$ cannot be put in $E$, no other slot could
remain in $G$, and yet no prime can be paid. In either case each $A_i$ fails at one but succeeds at $d$
because $p_i\mid d$, and $C$ fails at one but accepts the full support.
When the machine halts, every $p_i$ must be selected by the proof of
Proposition~\ref{prop:incomp}, so simultaneous payment leaves too little
for either minimal cost. Otherwise not even the separate tests all pass.
Thus all promises hold, and success is equivalent to halting.

Even if all programming sets are empty, for any fixed $d>0$ take a fixed $h$
with $4^h>d$. Encode halting on the empty set with $q>d$, possible by padding the programs with
unused instructions. The resulting descriptions are distinct, so their
injective positive integer codes are unbounded. By the formula
$q=1+2B^2 u$ in \J{19}, where the integer $B$ has a prime factor with
exponent equal to the code plus three, one can effectively ensure $q>d$. If the machine halts, the $h$-th
power already succeeds at $1$; otherwise all generators of $\B$ are nontrivial
squares, so $\B^h$ contains no divisor of $d$ and $q$ is unavailable.

\secx{An associative law on spectra alone}\label{sec:combine}
Suppose the factors have already been grouped into blocks $H_1,\ldots,H_g$.
We now know the scalar spectrum of each block, but not its internal slots
or designated primes. Theorem \ref{th:oracle} cannot simply be applied to
blocks as if they were single slots: a block may have no successful prime.
Nevertheless the spectra alone determine the answer.

\lead{Two arithmetic operations.}
Write uniquely $x=a m^2$, $y=b n^2$ with $a,b$ squarefree and set
\[
             x\diamond y=\lcm(a,b)(mn)^2,\quad
             A\diamond B=\uparrow\{x\diamond y:x\in A,\ y\in B\}.
\]
That is, add the even parts of the prime exponents and take the maximum
of the two parity bits. This is associative, commutative, unital and
monotone for divisibility: at a prime with fixed second exponent $f$, the
map sends $e$ to $e+f$ if $f$ is even and to $2\lfloor e/2\rfloor+f$ otherwise.
The induced operation on upward-closed sets has the same properties, with unit $\N$.

Write $V(d)=\{p:v_p(d)>0\text{ and even}\}$. For nonempty $F\subseteq V(d)$
and $p\in F$ put $Q_F=\prod_{t\in F}t$, $d_{F,p}=d Q_F/p^2$. Define
\[
 \mathcal K(A)=A\ \cup\
 \{d:\exists\,\varnothing\ne F\subseteq V(d),\
                            d_{F,p}\in A\ \text{for every }p\in F\}.
\]
One exponent in $F$ is lowered by one and all the others in $F$ raised by one.
All exponents outside $F$ stay fixed.

\begin{lemma}\label{lem:closure}
$\mathcal K$ is a closure operator on upward-closed sets and
$\mathcal K(A)\diamond B\subseteq\mathcal K(A\diamond B)$.
\end{lemma}
\begin{proof}
Extensivity and monotonicity are immediate. If $F$ witnesses membership of $d$
and $d\mid e$, retain $F'=F\cap V(e)$. At deleted positions the exponent has
increased by at least one. Thus $d_{F,p}\mid e_{F',p}$ for $p\in F'$; if
$F'$ is empty then any $d_{F,p}$ divides $e$. This proves upward closure.

Suppose $d\in\mathcal K(\mathcal K(A))\setminus\mathcal K(A)$. Choose a maximal
nonempty $F$ for which every $d_{F,p}\in\mathcal K(A)$. For some $p$, $d_{F,p}\notin A$;
let $U\subseteq V(d_{F,p})=V(d)\setminus F$ be a nonempty witness.
Then $F\cup U$ works too. The old tests are multiplied by $Q_U$, and at
$t\in U$ we have $d_{F\cup U,t}=p^2(d_{F,p})_{U,t}\in A$.
This contradiction proves idempotence.

Finally take $x$ entering $\mathcal K(A)$ via $F$, take $y\in B$ and set
$z=x\diamond y$, $F'=\{p\in F:v_p(y)\text{ even}\}$.
If $F'$ is nonempty then $F'\subseteq V(z)$ and
\[
                 z_{F',p}=x_{F,p}\diamond y\qquad(p\in F').
\]
At each deleted position the parity bit of $y$ absorbs the increase by one.
If $F'$ is empty then $x_{F,p}\diamond y=z/p^2$ for any $p\in F$.
Both cases suffice, as does $x\in A$ by definition.
\end{proof}

\lead{What is formal about this product.}
The compatibility in Lemma~\ref{lem:closure} and its commuted version
are precisely the nucleus criterion on the ordered monoid of up-sets
\cite[Proposition~3.2]{Elliott}. Thus associativity on the closed elements
is a general consequence, also proved directly below. The tensor-specific
claim is the identification of this particular closure with the scalar law.

\begin{theorem}[Composition of scalar spectra]\label{th:compose}
On $\mathcal K$-closed upward-closed sets, $A\star B=\mathcal K(A\diamond B)$
is associative and commutative with unit $\N$. Spectra of encoded lists are
closed, and for any nonempty blocks of encoded slots,
\[
 \boxed{\quad
    \D(H_1\bo\cdots\bo H_g)=\mathcal K\bigl(\D(H_1)\diamond\cdots\diamond\D(H_g)\bigr)
                           =\D(H_1)\star\cdots\star\D(H_g).\quad}
\]
\end{theorem}
\begin{proof}
By Lemma \ref{lem:closure},
$\mathcal K(\mathcal K(A)\diamond B)=\mathcal K(A\diamond B)$:
use extensivity in one direction and compatibility followed by
idempotence in the other. Both parenthesizations of a triple therefore
reduce to $\mathcal K(A\diamond B\diamond C)$. The unit claim follows
from closedness, and commutativity is immediate. Write $S=\D_1\diamond\cdots\diamond\D_k$ for the single slots.
Each spectrum is generated by one prime and squares. Thus $S$ consists exactly
of the scalars for which some $E$ in Theorem \ref{th:cost} admits a
\emph{single} witness $Q_{P_E} b\mid d$, $b\in\B_G$, with $Q_\varnothing=1$.

If $d$ satisfies \eqref{cost}, let $F=P_E\cap V(d)$. Take actual products
of normalized denominators as witnesses, so all costs are squares. If $F$ is
empty then the witness at $d$ leaves room to pay every odd-exponent prime in
$P_E$ once, giving $d\in S$. Otherwise for $p\in F$ take a witness
$b_p\mid d/p$. Then $Q_{P_E}b_p\mid d_{F,p}$: at $p$ the even exponent in
$b_p$ is at most $v_p(d)-2$, elsewhere in $F$ there is an extra unit and
odd exponents have slack. Thus $d\in\mathcal K(S)$.

Conversely $d\in S$ already gives \eqref{cost}. If instead $d$ enters via $F$, take witnesses $E_p$ and square costs $b_p$
for $d_{F,p}\in S$. Set $E=\bigcup_p E_p$. All $b_p$ still cover $G$ by
dropping slots. Indeed $b_p\mid d/p$: on $F\setminus\{p\}$ the increase
from an even to an odd exponent cannot help a square cost, and at $p$
the exponent has decreased by one. For $t\in P_E\setminus F$,
choose $E_p$ using $t$. Then $t b_p\mid d_{F,p}$ and the exponent at $t$
was unchanged, so $b_p\mid d/t$. Every selected prime divides $d$, since the tests
introduce no primes outside its support, and any $b_p$ witnesses the test
at one. This proves \eqref{cost}.
Hence $\D(L)=\mathcal K(S)$. Apply this also to the individual blocks
and remove their inner closures by the first identity.
\end{proof}

\lead{Recovering all row profiles without ungrouping.}
For squarefree $a$ write $U(a)=\{1\}\cup\mathcal P(a)$.

\begin{theorem}[Profiles from block spectra]\label{th:block}
For any nonempty blocks as above, $\Phi_{H_1\bo\cdots\bo H_g}(J)$ holds if and
only if there exists a positive squarefree $a$ such that
\[
 \boxed{\ \forall u\in U(a)\ \exists m_{1u},\ldots,m_{gu}\in\N:
 \quad u\prod_j m_{ju}^2\in J,\qquad a m_{ju}^2\in\D(H_j)\quad(1\le j\le g).\ }
\]
\end{theorem}
\begin{proof}
For the forward direction take $a=Q_P$ in Theorem \ref{th:profile}.
Group the actual square costs for each test by block to obtain $m_{ju}^2$.
In each block $a$ pays all its selected primes simultaneously.

Conversely apply Theorem \ref{th:cost} in each block $j$ at each
$a m_{ju}^2$, obtaining sets $E_{ju}$ of slots. Take $E$ to be their union.
At test $1$ of each such application the ordinary square cost $c_{ju}$ divides
$a m_{ju}^2$, hence divides $m_{ju}^2$. Removing slots subsequently included
in $E$ only reduces the requirements.

For $v\in P_E\cap\mathcal P(a)$ take $u=v$ and combine the $c_{jv}$.
Their product times $v$ lies in $J$; similarly the test at $1$ works.
For $v\in P_E$ not dividing $a$ take $E_{ju}$ using $v$.
In this block switch to the square cost $c'$ from its test at $v$.
Then $v c'\mid a m_{ju}^2$, hence $v c'\mid m_{ju}^2$.
Use $c_{\ell u}$ for every other block $\ell$. The product times $v$ divides
$\prod_\ell m_{\ell u}^2\in J$. Downward closure gives all the required tests
of Theorem \ref{th:profile}.
\end{proof}

For $g=1$ this shows that an encoded list's entire scalar spectrum determines
its row profiles. For $J=\downarrow d$ the block queries require only divisors of
\[
                       d^+=d\prod_{p\in V(d)}p,
\]
since $a$ is supported on divisors of $d$ and every $m_{ju}^2$ divides $d$.
Theorem \ref{th:compose} also gives this range. This is a finite reduction,
not an algorithm for computing the block spectra.

\lead{Why the extra exponent can matter.}
Use Proposition \ref{prop:incomp} for two primes $p,t$, writing
$A=A_1$, $B=A_2$. Let $C'$ be programmed on $\{p,t\}$ to accept
output zero exactly when $t$ is present. On this support its sole minimal
cost is $t^a$. Form the two blocks
\[
               H=A^{[m]}\bo C,\qquad H'=A^{[m]}\bo C'.
\]

Among divisors of $d=p^a t^a$ both blocks succeed exactly on the multiples
of $p t^a$. Indeed avoiding $p$ would require at least $2m+a>2a$ prime factors
counted with multiplicity. After paying $p$, only $t^a$ can pay the final slot.
But $H\bo B^{[m]}$ succeeds at $d$, whereas $H'\bo B^{[m]}$ fails there.
In the latter case $t$ must be selected by the same count and $d/t$ does
not cover $C'$. The two blocks are distinguishable at $p^{a+1}$:
$H$ can pay $p$ and $p^a$, whereas $H'$ cannot cover $C'$.
Thus one cannot in general replace the divisors of $d^+$ by those of $d$
for blocks. For individual encoded slots Theorem \ref{th:oracle} still applies.

\lead{No bounded number of primes per closure step suffices.}
Use Proposition \ref{prop:incomp} with $s$ primes and let $S$ be the simultaneous
set in the proof of Theorem \ref{th:compose}. Then
$d\in\mathcal K(S)\setminus S$. For every nonempty proper $F\subsetneq P$
and $p_i\in F$ one has in fact
\[
                            d_{F,p_i}\notin\D(L).
\]
Indeed the exponent at $p_i$ has fallen to $a-1$, so $C$ must pay a multiple
of $b_i$. After $b_i$ we have only $p_i^{a-1}$ and one copy of each prime in
$F\setminus\{p_i\}$. If some designated prime $p_j$ is not selected, the
$m$ copies of $A_j$ require $m$ nontrivial squares, possible only at $p_i$.
But $2m>a-1$. Hence all $p_j$ must be selected. For $p_j$ outside $F$,
lowering its exponent by one now leaves two exponents below $a$, so $C$
cannot be covered at this test.

Any iteration restricted to sets of size less than $s$ stays inside
$\D(L)$ by closedness. The missing tests above prevent it from ever
adjoining $d$. Thus a single round of closure suffices, but its number
of simultaneous tests is unbounded. This is consistent with associativity
of the binary operation $\star$, which uses the full closure internally.
The examples here invoke the same coding and common-support results as
Proposition \ref{prop:incomp}.

\lead{Evaluation on finite lists of generators.}
On a fixed finite prime support let $M$ be the minimal generators of an
upward-closed set $S$. For fixed $F$ choose $x_p\in M$ for each $p\in F$.
The test $x_p\mid d_{F,p}$ is equivalent to
\[
             p^2 x_p/\gcd(p^2 x_p,Q_F)\mid d.
\]
Take the least common multiple over $p$, then round the exponents in $F$
up to positive even integers. This gives the least solution for those choices.
Combine all the results with $M$ and remove nonminimal elements.
Singletons $F$ are redundant. To test just one $d\notin S$, start with
$F=V(d)$ and delete $p$ whenever $d_{F,p}\notin S$. The remaining set is
nonempty precisely for success, since shrinking $F$ only replaces the
surviving test values by divisors.

For example, on support $\{3,7\}$ take up-sets generated by $21$ and by
$9,49$, respectively. The $\diamond$ product is generated by $189,1029$.
Closure adds $441$, since $441\cdot21/3^2=1029$ and $441\cdot21/7^2=189$.
These are the three minimal values: a new minimal value must use both
primes, so both exponents must be positive and even, making it a
multiple of $441$. This is an example of the arithmetic operation alone.

\lead{Comparison with integral closure.}
For fixed prime support, exponent up-sets can be viewed as exponent
sets of monomial ideals. The usual integral closure then takes the lattice
points in the Newton polyhedron \cite[Lemma~2.5(1)]{Dongre}. It is
incomparable with $\mathcal K$ on general up-sets. For the generators
$(4,0),(0,4)$ the midpoint $(2,2)$ lies in the Newton polyhedron.
Neither singleton test works, and the two-coordinate test gives
$(1,3),(3,1)$, both outside the up-set. Conversely the generators
$(1,3,3),(3,1,3),(3,3,1)$ put $(2,2,2)$ into $\mathcal K$ by the
three-coordinate test, whereas every point of their Newton polyhedron
has coordinate sum at least seven. No claim of realization of these
two up-sets by the pencil is needed.

\secx{Check of the arithmetic inputs}\label{sec:arith}
For clarity we detail what is used from \cite[Section~5]{J}.
This is a statement for the given encodings, not a new proof of existence
of the shifted-prime parameters. Write $b_0$ for the fixed Pell coordinate.
Here $e$ is positive, even and squarefree, $p$ is its only prime factor
that is $3\bmod4$, and $e$ is $6$ or $14\bmod16$.

\subsection{Integral witnesses for rational representations}
To distinguish the denominator from the ordinary block dimension, call
it $d_0$ only in this subsection. The system in \J{23} is
\[
 A_0^2-e d_0^2=1,\qquad
 z_1^2+z_2^2+e z_3^2+e z_4^2=1+8e(A_0-2).
\]
If $d_0=0$, then $A_0=\pm1$ and the right side of the second equation
is negative. At $p$ the valuations of $A_0^2$ and $ed_0^2$ have opposite
parity when both are nonzero. No negative minimum can produce a unit.
Also, for a nonzero pair $(x,y)$,
\[
                v_p(x^2+y^2)=2\min(v_p(x),v_p(y))
\]
since $-1$ is not a square modulo $p$. Applying the same parity argument
to the two binary summands in the quaternary form shows that all four
$z_i$ are integral at $p$.

For any integer $M>0$ one can arrange $M\mid d_0$ in integral solutions.
The given positive Pell unit, greater than one, has finite order modulo
$M$ in the unit group of $\Z[\sqrt e]/M\Z[\sqrt e]$ (for $M=1$ the
condition is vacuous). Arbitrarily large positive powers with exponent
divisible by this order have the required $d_0$ and give $A_0$ tending to
infinity. The quaternary target is a unit square at all primes dividing
$2e$: at two it is one modulo eight, and at each odd prime dividing $e$
it is one modulo that prime. At every other prime $\ell$, the ternary
subform $X^2+Y^2+eZ^2$ represents every residue primitively. Set $Z=1$;
two translates, with one reflected, of the set of squares modulo $\ell$
must meet, since both have size $(\ell+1)/2$. The derivative in $Z$ is
a unit, so the solution lifts. In particular this gives isotropy by taking
the target zero. At the remaining, possibly anisotropic primes the target
is a unit, so the required valuation bounds are uniform.

Kloosterman's theorem in the form stated in \cite[p.~8]{H} therefore
applies to the fixed positive definite integral quaternary form for all
sufficiently large such targets. Thus a rational representation of
$H(v)$ by a test form $F$ gives integral witnesses for $F=d_0^2H(v)$ by
choosing $M$ to clear the representing denominators.

\subsection{Common reduction and the two extra choices}
For the additional first-system test \cite[Eq.~(5.5)]{J} the form is $X^2+Y^2+eZ^2$ and the
target is $1+64e(8e-1)v^2$. A pole of $v$ at $p$ gives odd valuation and
a leading square class opposite to that of $e$: after division by $ev^2$
the unit reduces to $-64$ modulo $p$. This cannot be represented:
the binary part has even valuation and the last summand has the class of $e$.
When $v$ is integral at $p$, so are all new witnesses there by the same
parities. Conversely, for such $v$ the target is a unit square at $p$.
At the other odd primes of $e$, $-1$ is a square.
At two, $-e/2$ is $1$ or $5\bmod8$, hence a sum of two squares, as is $-e$.
At good odd primes a nondegenerate ternary form is isotropic.
For example, over a good odd residue field diagonalize, set one coordinate
to one, and use the same intersection of scaled square sets as above.
The resulting isotropic vector lifts by a unit derivative. An isotropic
nondegenerate ternary form contains a hyperbolic plane and hence represents
every scalar. Real solvability and Hasse--Minkowski
\cite[Chapter~VIII, Theorem~3.5(b) and Corollary~3.6]{M} now give a
rational representation.
For a homogenized zero with last coordinate zero, the form itself is
isotropic and hence represents every scalar.

The extra test is applied to all main variables, including selectors
and earlier witnesses. Its own new witnesses are integral at $p$ by
the preceding argument. Inactive variables vanish. Thus every variable
to be stored is integral at $p$. Extra denominators $m_i$ are units there and the extra tags
have the same integrality test. The zero rules and storage by multiplication
by $e$ give common residues on every normalized first-system point:
the main unknowns are stored as $ev$ and $ev^4$, the tags and outer
flags as $ev$, all zero modulo $p$. The system selector, literal constants
and input are fixed. Integer gates and copying preserve the residues,
including along the appended power chain. For the special point use the three rational
tags of \J{28} with $R=e/p$ and the first extra choice, namely
$1/(Rm_1),1/R,0$. They are integral at $p$, so integral test witnesses
are available. The stored values
are $p/m_1,p,0$ and the only other possible nonintegral stored input is
$e/m_1$. The terminal degree bound gives \eqref{special}.

\subsection{The ordinary family}
The second clause in \cite[Section~5.5]{J} imposes
$2\sum_{i=1}^4 v_i^2+3\sum_{i=5}^8 v_i^2=1$ and the tests (5.4)
on these eight variables. No accepted computation is required in this clause.
For the eight ordinary-point variables in Section \ref{sec:points} the only
possible denominator prime $\rho$ avoids $2eb_0$. In (5.4) of \cite{J}
the target $1+64 b_0 e^3 v^2$ for the form $X^2-eY^2+b_0Z^2$ is a unit
square at all primes dividing $2eb_0$; all other finite places are good.
For the sum of three squares only two requires checking.
The target $1+7v^4$ is a unit square for $v$ even and $8\bmod16$ for $v$
odd. In the latter case the quotient by four is $2$ or $6$ modulo eight;
subtract $1$ or $1+4$, respectively, to leave a unit square. Apply Hasse--Minkowski and the denominator construction
above. The additional first-system tests work with integral witnesses as
well. Use the preassigned Pell pair with integral four-square witnesses for
its inequalities, set the branch flags accordingly, and set inactive
variables to zero. The extra integrality tests on earlier witnesses
remain solvable since the latter were chosen integral. No new denominator prime is introduced.
This proves the ordinary-point input for every sufficiently large $\rho$
and every allowed odd numerator, before the finite residue selection.

\lead{Scope of the input verification.}
For given encoded slots the main proofs use the local arithmetic and
coordinate rules just verified. Only the claims involving prescribed
records, the interpretation of certain low costs and the decision
reductions use the additional programming theorems of \cite{J}.
No direct-sum estimate or modification of the original pencil is involved.

\section*{Methodology and AI assistance}
OpenAI ChatGPT and Codex were used extensively in developing the arguments,
including the three-coordinate induction, in searching for counterexamples,
in surveying the literature and in drafting and revising the manuscript.
The text is primarily AI-generated. Exact integer and rational computations
in Python were used to test finite models of the matrix operations, including
examples in which a required congruence was deliberately violated.
These checks served to detect errors. No computational check is used as
a premise in the proofs, and no formal verification is claimed.

\end{document}